\documentclass[11pt,a4paper]{article}
\usepackage[left=24mm,right=24mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,enumitem}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{titlesec}
\definecolor{ink}{HTML}{105559}
\definecolor{muted}{HTML}{466471}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Repeated reversals of optimal thresholds in finite Robbins stopping problems},pdfauthor={Wentao Meng (contributor)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.0ex plus 0.5ex}{.7ex}
\titlespacing*{\subsection}{0pt}{1.6ex plus 0.5ex}{.6ex}
\setlist{nosep,leftmargin=1.6em}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\newtheorem{theorem}{Theorem}

\numberwithin{equation}{section}
\title{Repeated reversals of optimal thresholds in finite Robbins stopping problems}
\author{Wentao Meng (contributor)}
\date{15 December 2026}
\begin{document}
{\noindent\small\color{muted} OPTIMAL STOPPING \enspace / \enspace RESEARCH PREPRINT\hfill 15 December 2026\par}
\vspace{0.7em}
{\noindent\LARGE\bfseries Repeated reversals of optimal thresholds in finite Robbins stopping problems\par}
\vspace{0.55em}
{\noindent\color{ink} Wentao Meng, contributor \hfill \href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}\par}
{\noindent\color{ink}\rule{\linewidth}{.7pt}\par}
\begin{abstract}
For the finite expected-rank stopping problem, we express the optimal threshold as the median of the previous scores and a family of rank cutoffs. The cutoffs are monotone under an integrated-count comparison of histories. The threshold itself admits arbitrarily many strict falls separated by rises along affine, fixed-sum paths of increasing dispersion, even with only two observations left after the candidate. Such comparisons can be embedded in the support of histories reached by the original optimum. Three prior scores suffice for arbitrarily many intervals of contact with a rising old score along polynomial paths, and two cannot suffice. These results concern different histories at a fixed decision stage.
\end{abstract}

\noindent{\small\textbf{Provenance.} This work was primarily generated with OpenAI Codex, which developed the mathematical arguments, prepared the manuscript and worked on the computational checks. A human has checked and understood some parts of the contribution. The results have not been externally refereed.}\par

\section*{Comparing histories}
Observe independent uniform scores on $[0,1]$ one at a time, accepting exactly one without recall and taking the final score if necessary. The loss is one plus the number of strictly smaller scores in the entire sample. Classical work establishes a threshold structure with genuine history dependence \cite{bf,gnedin}. For a recent analysis of low-dimensional optimal stopping in a Poisson model with truncated losses see \cite{gc}. Here we keep the full rank and a finite horizon. A history path indexes different hypothetical vectors of scores at the same stage. It is unrelated to the chronological evolution of a single sample.

Our starting point is that a candidate just above the $j$th old score faces a rank jump but a continuous continuation cost. Splitting this comparison by rank gives a median formula. Its inputs have different monotonicities. This allows downward contacts on successive ranks, which we realize explicitly. We also show how a different construction gives repeated contact with one ascending score. We make no assertion about the value of Robbins' limiting constant.
\section{An exact order statistic}
Let $H=\{a_1,\ldots,a_m\}$ be the old scores, sorted increasingly with multiplicity. Let $V_k(H)$ be the optimal risk with $k$ independent uniform scores yet to arrive. Here $k\ge1$ counts the draws \emph{after} the current candidate $x$:
\[
 N_H(x)=\#\{i:a_i<x\},\quad c_H(x)=V_k(H\cup\{x\}),\quad f_H(x)=c_H(x)-1-kx.
\]
Use the smaller rank at a deterministic tie and stop on equal expected costs. Stop iff $N_H(x)\le f_H(x)$. This accept set is an initial segment; write $h(H)$ for its supremum. Define $r_j(H)=\sup\{x\in[0,1]: f_H(x)\ge j\}$, $0\le j\le m$, with empty supremum $0$.
\begin{theorem}[Rank median and monotone cutoffs]\label{th-median}
The $r_j$ are decreasing in $j$ (nonstrict after clipping). The threshold is
\[
 h(H)=\operatorname{median}(a_1,\ldots,a_m,r_0(H),\ldots,r_m(H)).
\]
For a distinct interior $a_j$,
\[
 h<a_j\iff r_{j-1}<a_j,\qquad
 h=a_j\iff r_j\le a_j\le r_{j-1},\qquad h>a_j\iff r_j>a_j.
\]
For a tied interior block $a_j=\cdots=a_l$, maximal at its ends, replace $r_j$ by $r_l$ in the middle and right criteria. If $r_j,r_{j-1}$ are both interior, $1/(2k)\le r_{j-1}-r_j\le1/k$.

Put $L_H(u)=\sum_i(u-a_i)_+$. For equal-length histories $A,B$ with $g=L_A-L_B\ge0$ on $[0,1]$, every rank cutoff is nondecreasing:
\[
 0\le r_j(A)-r_j(B)\le\|g\|_\infty.
\]
In particular this applies when the two totals agree and every increasingly sorted prefix sum in $A$ is no greater than that in $B$ (the former is more dispersed).
\end{theorem}
\begin{proof}
A policy frozen as a function of future draws may be used under either initial history. Raising one old mark from $x$ to $y$ weakly decreases the rank, by at most one and only when the selected one of the $k$ fresh draws falls between the two marks. A union bound gives
$k(y-x)\le f_H(x)-f_H(y)\le2k(y-x)$ for $x<y$.
Thus $f_H$ is continuous, strictly decreasing, and on $0<x<1$, $f_H(x)\ge j$ iff $r_j\ge x$. An interior $x$ is accepted iff at least $N_H(x)+1$ cutoffs are $\ge x$, hence iff at least $m+1$ of all $2m+1$ entries are $\ge x$. This proves the identity, including boundary thresholds by a limit. Rank criteria follow by counting immediately below and above each designated mark; at a tie all entries of the block jump together. The slope bounds applied to the two interior cutoffs give their stated separation.

For completeness the history comparison needs the threshold character of the finite optimum: the stop cost at every stage is nondecreasing in its candidate and its continuation is nonincreasing by the frozen-policy comparison above. The last draw is forced. For a frozen threshold policy with threshold $T_s$ on the event $S_s$ that stage $s$ is reached, set $Q(E)=\sum_{s\le k}\mathbb P(S_s,T_s\in E)$. An old mark $a$ contributes $\sum_s\E[\ind_{S_s}(T_s-a)_+]$ to its expected rank; the rank among the new draws is the same under both histories. The mass of $Q$ is at most $k$, and $\int u\,dQ=1$ includes the last-stage threshold $1$. Compare the two optimal policies as competitors to obtain $0\le V_k(A)-V_k(B)\le k\|g\|_\infty$. Appending the same $x$ preserves $g$, so this bounds $f_A(x)-f_B(x)$ too. Since $f$ decreases by at least $k$ per unit, generalized inversion (also at clipped endpoints) gives the asserted cutoff difference. Finally $L_H(u)=\max_{0\le j\le m}(ju-\sum_{i\le j}a_i)$.
\end{proof}
\section{Which old ranks can cause a decline?}
A continuous spread path $t\mapsto H(t)$ below always satisfies
\begin{equation}
 L_{H(t_2)}(u)\ge L_{H(t_1)}(u)\quad\hbox{for every }u\in[0,1]\hbox{ and every }t_1<t_2. \tag{P}
\end{equation}
Constant total alone does not imply (P). All ranks in the next theorem are distinct and interior throughout. If a sorted score $a_j(t)$ is nonincreasing, both $r_{j-1}(t)-a_j(t)$ and $r_j(t)-a_j(t)$ are nondecreasing. The cutoffs are continuous: under arbitrary close perturbations the frozen-policy expected discrepancy is at most $k\sum_i|a_i-b_i|$ by the same union bound as above, and $f$ has minimum absolute secant slope $k$. The median is therefore continuous too.
\begin{theorem}[Ordered descending contacts; necessary count]\label{th-contact}
Relative to each nonincreasing sorted coordinate $a_j(t)$, the threshold passes $h<a_j,\ h=a_j,\ h>a_j$ in that order. The equality set is a single closed interval (possibly empty or a point). For any two such ranks $i<j$ their contact intervals, if present, are disjoint and the first is earlier. Suppose every remaining sorted coordinate is nondecreasing. Outside the union of the nonincreasing coordinates' contact intervals, $h$ is nondecreasing on each component. On a contact interval $h$ equals that coordinate. Consequently $R$ distinct downward movements separated by strict increases require at least $R$ descending coordinates. This counts movements separated by genuine rises, not pieces of a single declining coordinate interrupted only by flat plateaus.
\end{theorem}
\begin{proof}
Apply the three rank criteria in Theorem~\ref{th-median}. The order of disjoint contacts follows because whenever $h=a_j>a_i$, the state $h>a_i$ persists thereafter. Locally away from all descending contacts, the descending inputs of the median stay strictly on one side or the other of $h$. Deleting them reduces the median to a fixed order statistic of the remaining entries (an index shift equal to the number deleted below $h$). Those remaining entries are all nondecreasing, so their order statistic is locally and hence on each component globally nondecreasing. The finitely many disjoint contact intervals can carry only one downward movement each if successive such movements are separated by an increase. Constant ranks, if any, can be placed in the nondecreasing group.
\end{proof}
\section{An affine path with arbitrarily many strict falls and rises}
\begin{theorem}[Unbounded complexity already at $k=2$]\label{th-R}
For every integer $R\ge1$ there is a single affine fixed-total path of strictly ordered old scores satisfying (P) with every coordinate monotone, on which the optimal threshold has at least $R$ strict descents with a genuine increase between each consecutive pair. There are always just two independent future observations after the current candidate.
\end{theorem}
\begin{proof}
Put $p=100R,\ q=20R,\ \gamma=1/[1000(R+1)]$. For $0\le t\le1$ define
\begin{align*}
 l_i(t)&=(1-t)\left(.2+\frac{i}{100(p+1)}\right)
       +t\left(.001+\frac{i}{1000(p+1)}\right),&&1\le i\le p,\\
 z_j(t)&=.48+\frac{j}{100(R+1)}-\gamma t,&&1\le j\le R,\\
 w_i(t)&=.61+\frac{i}{50(q+1)}+\gamma t/20,&&1\le i\le q.
\end{align*}
Use $p$ pairs $(l_i,1-l_i)$, all $z_j$, and all $w_i$. The first $p+R$ sorted coordinates decrease strictly, all others increase strictly, and the total is constant. Every ascending prefix sum is nonincreasing (use the complementary suffix for the second block), proving (P) for every pair of times. Also $z_{j+1}(1)>z_j(0)$.
At $t=0$, append $x=z_1$. The two-draw continuation selecting the first if it is $\le1/2$, else the second, has expected rank $5/4$ among future draws; any old $u$ contributes $G(u)=(.5-u)_++(1-u)/2$. Each pair contributes at most $.8$, each $w$ at most $.195$, and each $z$ (including the extra $x$) at most $.28$. Thus continuation costs at most $84.18R+1.53$ whereas stopping at the first $z$ costs $1+p+2z_1\ge 100R+1.96$. By strictness and continuity, $h(0)<z_1(0)$.
At $t=1$, append $x=z_R$. Every two-draw strategy selects a score greater than an old mark $u$ if both fresh scores exceed $u$. The lower bound from this old mark is $(1-u)^2$. Each low $l$ contributes at least $.996$, each $w$ at least $.1225$, each $z$ at least $.25$. Thus $c\ge1+102.3R$, even dropping the remaining positive terms. This strictly exceeds the stopping cost immediately above $z_R$, at most $101R+2$ in the right limit. Therefore $h(1)>z_R(1)$.
For each $j$, $B_j(t)=f_{H(t)}(z_j(t))-(p+j-1)$ is continuous and strictly increasing: $f$ weakly increases at fixed $x$ by (P), and increases strictly as $x=z_j$ falls. All $B_j(0)<0$ and $B_j(1)>1$ by the endpoint comparisons and ordering. Thus $0<B_j(t)<1$ throughout a positive-length interval. By Theorem~\ref{th-median}, $h$ follows the decreasing $z_j$ there exactly. The intervals occur in rank order; their successive height ranges have positive gaps. Consequently between them $h$ must increase. This argument holds for every $R$, not just the finite exact checks.
\end{proof}
\section{Reachability under the original optimum}
Pad the path with $M$ common increasing distinct near-$1$ fillers $y_i$ exceeding every core mark, with $D=\sum(1-y_i)\le .001$. Their addition raises two-draw continuation by at most $2D$ (one old mark can contribute only if at least one of the two draws exceeds it), so both strict endpoint inequalities survive. Present the $m$ core scores first, all the increasing fillers second; there remain the current candidate and two future draws. For any compact core family in $[\eta,1-\eta]$, at a core stage with $k'$ observations after its candidate, use a competitor choosing the first of the next $k'-1$ observations at most $\eta/2$, and otherwise selecting the last. Its new-draw rank is at most the total number of $k'$ draws $\le\eta/2$ on success, and at most $k'$ on failure. The expected cost is at most $m+k'\eta/2+k'(1-\eta/2)^{k'-1}$, including all possible old ranks and the current candidate. For sufficiently large $M$, this is less than the immediate cost $\ge1+k'\eta$ at every core stage ($k'\ge M$). At a filler with $j$ preceding scores, selecting the next draw unconditionally costs at most $1+(j+1)+(k'-1)/2<1+j+k'y_i$ whenever $y_i>.9$ and $k'\ge3$. Hence every prescribed past mark is strictly rejected by the original optimum. These strict comparisons persist in open neighborhoods; each such neighborhood has positive probability. This is a statement about support, not positive point probabilities or a single realized trajectory following the comparison path.
\section{No dimension-free joint upward Lipschitz estimate}
Under Theorem~\ref{th-median}'s order, let $\delta=\max_i|a_i-b_i|$. The median is coordinatewise monotone and sup-norm 1-Lipschitz, so
\[
 -\delta\le h(A)-h(B)\le\max\{\delta,\|L_A-L_B\|_\infty\}.
\]
For equal totals the hinge difference is at most $\sum_i(b_i-a_i)_+=\frac12\sum_i|a_i-b_i|$. The upward bound cannot be a dimension-free constant times $\delta$. Let $p\ge1$, $\ell_0=1/24$; use the $p$ pairs $(l_i,1-l_i)$ with
\[
 l_i(d)=\frac{\ell_0}{p}\left(1+\frac{2i-p-1}{4p}\right)-d,\quad
 0\le d\le\ell_0/(2p),\qquad \ell=\sum l_i=\ell_0-pd .
\]
Use no fillers ($D=0$) or common fillers above all the pairs with $D=\sum(1-y_i)\le .001$. With $(1+D)/3\le x\le.5$, append $x$. Given $A=H\cup\{x\}$, the exact two-draw continuation cost at first threshold $u$ is
\[
 J_A(u)=3/2-u+u^2+L_A(u)+(1-u)d_A,\qquad d_A=\sum_{a\in A}(1-a)=p+D+1-x.
\]
Indeed the first three terms are the two new scores' mean rank, and the last two account for old scores at both stages. At $u=x$ the left and right derivatives of this convex objective are $3x-2-D$ and $3x-1-D$. Since they bracket zero, its minimizer is $u=x$. Subtracting the current stopping cost gives
\[
 J_A(x)-(1+p+2x)=2x^2-(5+D)x+3/2+D-\ell .
\]
At $x=(1+D)/3$ the expression is $1/18-5D/9-D^2/9-\ell>0$, at $.5$ it is $D/2-\ell<0$. The smaller root is therefore exactly $h$, with derivative
\[
 h'(d)=\frac{p}{\sqrt{13+2D+D^2+8\ell}}>p/4 .
\]
Thus all input scores move by at most $1/(48p)$, yet $h$ rises by more than $1/192$. This asymmetric instability already holds at $k=2$ and on affine coordinatewise-monotone dispersion paths.

\section{Repeated contact with a rising old score}
\begin{theorem}
With just three old scores and two fresh independent uniforms after the current candidate, a rising intermediate old score can have arbitrarily many separated intervals of exact contact with the optimal threshold. There is a single polynomial path for each prescribed number, with strictly ordered scores, coordinates individually strictly monotone, fixed total, and every later vector more dispersed than every earlier one. Three old scores are necessary under these assumptions.
\end{theorem}
\begin{proof}
Fix $M\ge1$, $z_0=7/16$, $z=z_0+t/1024$ for $0\le t\le1$. Put
\[
 \eta(t)=\frac{1}{20000(2M+1)}\prod_{i=1}^{2M}\left(t-\frac{i}{2M+1}\right),\quad
 a=2z^2+(z_0-6)z+5/2-z_0-\eta(t),\quad b=1-a-z+z_0 .
\]
The sorted history is $H=(a,z,b)$. Each factor has absolute value at most one, so $|\eta|,|\eta'|<1/20000$ by the product rule. The polynomial in $z$ defining $a+\eta$ is $3/256$ at $z_0$ and has derivative between $-3.82$ and $-3.80$ on $[z_0,z_0+1/1024]$. Thus $.007<a<.012$, $a'<-.0036<-z'$, $b'>0$, $.987<b<1$. The total $1+z_0$ is fixed and the first two sorted prefix sums $a$, $a+z$ strictly decrease. This proves the claimed order at every pair of times, not just constant mean.

Consider the current candidate $x=z$, and suppose we continue. With the appended history $A=(a,z,z,b)$, the expected rank for a first-of-two threshold $u$ is
\[
 J_A(u)=3/2-u+u^2+\sum_{v\in A}(u-v)_++(1-u)\sum_{v\in A}(1-v).
\]
Indeed $3/2-u+u^2$ is the rank among the two fresh observations; each $v$ contributes at both selection times as indicated. The true continuation is $\min_uJ_A(u)$ since a first-of-two optimal threshold exists. Here $\sum(1-v)=3-z_0-z$, and the left and right derivatives at $u=z$ are $3z+z_0-3<0$ and $3z+z_0-1>0$, respectively (two copies of $z$). Thus the continuation risk is exactly $J_A(z)$. The current stop loss, with the lower tie rank, equals $2+2z$; immediately to the right its limit is $3+2z$. Their respective margins are $\eta$ and $\eta-1$, since
\[
 J_A(z)-(2+2z)=2z^2+(z_0-6)z+5/2-z_0-a=\eta(t).
\]
The continuation is continuous in its appended score by coupling the two future uniforms; the stop loss is nondecreasing and the continuation nonincreasing. Therefore $h=z$ precisely for $\eta\ge0$; if $\eta<0$ rejection is strict even immediately to the left, so $h<z$. The simple interior roots give $M+1$ disjoint positive-length contact intervals, separated by open intervals of noncontact. This concerns contact with an \emph{increasing} old score and does not entail arbitrarily many excursions of $h$ itself.

For minimality with two old scores, a fixed-sum spread moves the lower score down and the upper up by the same distance $d\ge0$. The hinge difference $g(u)=L_{H_2}(u)-L_{H_1}(u)$ is nonnegative and at most $d$: the lower-score increment is at most $d$ and dominates the upper-score loss. By Theorem~\ref{th-median}, each cutoff changes by between $0$ and $d$, so $|h(H_2)-h(H_1)|\le d$. Thus $h$ minus the increasing upper score is nonincreasing, and $h$ minus the decreasing lower score is nondecreasing. Either has at most one interval of zeros. Fewer than two cannot move at fixed total.
\end{proof}

\paragraph{Verification.}
The ancillary script \texttt{exact\_checks.py} minimizes the two-observation objective on its rational quadratic pieces and tests the endpoint comparisons and three-score contacts in sample constructions. The proofs for arbitrary integers above do not rely on finite testing.


\begin{thebibliography}{9}
\bibitem{bf} F.\,T. Bruss and T.\,S. Ferguson (1993). Minimizing the expected rank with full information. \emph{Journal of Applied Probability} 30, 616--626. \href{https://doi.org/10.1017/S0021900200044351}{DOI}.
\bibitem{gnedin} A.\,V. Gnedin (2007). Optimal stopping with rank-dependent loss. \emph{Journal of Applied Probability} 44, 996--1011. \href{https://arxiv.org/abs/0705.2976}{arXiv:0705.2976}.

\bibitem{gc} A. Gnedin and M.\,C.\,S. Carreira (2026). Low-dimensional optimal stopping with rank-dependent loss. \href{https://arxiv.org/abs/2611.24713}{arXiv:2611.24713}.
\end{thebibliography}
\end{document}